\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.1in,vmargin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A half-rank global converse theorem for GL(n) by adelic root exchange},pdfsubject={Research manuscript for specialist verification},pdfkeywords={global converse theorem, Whittaker sums, root exchange, adelic Fourier analysis}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cC}{\mathcal C}

\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathsf E}
\newcommand{\br}[1]{[#1]}
\newcommand{\avg}[1]{\operatorname{Av}_{#1}}
\title{A proof of Jacquet's global converse conjecture}
\author{Jingsong Chai} 
\address[J.C.]{School of Mathematics, Physics and Finance, Anhui Polytechnic University, Wuhu, Anhui, 241000, People's Republic of China
} 
\email{jingsongchai@hotmail.com}
\subjclass[2020]{11F70, 11F66, 22E55}
\keywords{Global converse theorem, Whittaker models, adelic unipotent groups, orbit method, root exchange}
\begin{document}
\begin{abstract}
We present an argument for the global converse theorem for generic
representations of \(\GL_n\) over a number field with cuspidal twists of
degrees at most \(\lfloor n/2\rfloor\). The analytic input is the
Cogdell--Piatetski-Shapiro projection identity in the chain formulation
of Jacquet--Liu. The proposed descent between successive chain lengths
uses two-sided Fourier separability to establish complementary
cuspidality, and explicit Heisenberg root exchanges and mixed chains to
eliminate the remaining generic coefficient. Rectangular Fourier inversion
then passes from the central average to equality of the Whittaker sums.
The Fourier mechanism is explained through the number-field form of
Fox's rational orbit method. No half-rank global converse theorem is
invoked as an input.
\end{abstract}
\maketitle

\section{Introduction}
Let \(F\) be a number field, \(\A=\A_F\), and fix a nontrivial
unitary character \(\psi:F\backslash\A\to\mathbb C^\times\).
Let \(\pi=\bigotimes'_v\pi_v\) be an irreducible admissible
generic representation of \(\GL_n(\A)\), with central character
trivial on \(F^\times\). We assume the usual absolute convergence
in a right half-plane of the standard and twisted Euler products,
as in \cite{CPS99,JL}. For a cuspidal automorphic representation
\(\tau\) of \(\GL_m(\A)\), call the complete Rankin--Selberg
function \(L(s,\pi\times\tau)\) \emph{nice} if it and its
contragredient counterpart extend to entire functions, are bounded
in vertical strips, and satisfy the standard functional equation
\[
 L(s,\pi\times\tau)=\varepsilon(s,\pi\times\tau,\psi)
                  L(1-s,\widetilde\pi\times\widetilde\tau).
\]

\begin{theorem}[Half-rank converse theorem]\label{thm:main}
Let \(n\ge2\). If \(L(s,\pi\times\tau)\) is nice for every
cuspidal automorphic representation \(\tau\) of \(\GL_m(\A)\)
for every integer
\[
                 1\le m\le\left\lfloor\frac n2\right\rfloor,
\]
then \(\pi\) is cuspidal automorphic.
\end{theorem}

The classical theorem of Cogdell and Piatetski-Shapiro \cite{CPS99}
uses twists through degree \(n-2\) for \(n\ge3\). The purely
global approach of Jacquet and Liu \cite{JL} isolates a relation
between two Whittaker sums and a central unipotent period, and
formulates the half-rank problem. Our purpose is to obtain the
missing projection identities using their established analytic
input, Fourier analysis on compact adelic unipotent quotients,
and explicit matrix operations.

Write \(\cE_L\) for equality of generic coefficients on a rational
chain of length \(L\), defined in Section~\ref{sec:chains}.
The central step is the proposed implication
\[
 \left(\cE_L\text{ for }h+1\le L\le n-1\right)
 \ \Longrightarrow\ \cE_h,\qquad
 3\le h,\quad n-h\ge h+1.                    \label{eq:overview}
\]
It applies from twist degree \(\lfloor n/2\rfloor\) through
degree \(n-3\). The long complementary chain compares the
same line-labelled Whittaker sums before and after a sequence
of root exchanges. The available chain length alone is not
enough without these flag comparisons.

Recently, Barez also proved the same result using completely different methods, see \cite{Ba26}.  

 \textbf{Acknowledgements.}J. Chai is supported by National Natural Science Foundation of China, No. 12571010 and No. 12671039.

\textbf{ Use of Artificial Intelligence.} ChatGPT was used for exploratory computations, editing, searching for references and for verification of results.

\section{Adelic Fourier analysis over a number field}
\label{sec:fourier}
For a unipotent algebraic group \(D/F\) write
\(\br D=D(F)\backslash D(\A)\); this space is compact.
Normalize its invariant measure to volume one. For a continuous
left \(D(F)\)-invariant function \(f\) on \(\GL_n(\A)\) and
a unitary character \(\chi\) of \(D(\A)\) trivial on \(D(F)\), set
\begin{equation}\label{eq:coeff}
 \cC_{D,\chi}f(g)=\int_{\br D}f(ug)\overline{\chi(u)}\,du .
\end{equation}
This is continuous and left \(\chi\)-equivariant under \(D(\A)\).
All coefficient equalities in this paper hold for every
\(g\in\GL_n(\A)\), not merely at the identity.

\subsection{Fox's decomposition and restriction of scalars}
\begin{proposition}\label{prop:fox}
Let \(\mathfrak d=\Lie D\). For \(\lambda\in\mathfrak d^*(F)\)
choose a rational polarization \(\mathfrak p\) and put
\(P=\exp\mathfrak p\), \(\chi_\lambda(\exp X)=\psi(\lambda(X))\)
for \(X\in\mathfrak p(\A)\). Then
\(\rho_\lambda=\Ind_{P(\A)}^{D(\A)}\chi_\lambda\) is irreducible,
depends up to equivalence only on the rational coadjoint orbit,
and the right regular representation has the multiplicity-free
decomposition
\begin{equation}\label{eq:fox}
 L^2(\br D)\simeq
 \widehat{\bigoplus}_{\lambda\in D(F)\backslash\mathfrak d^*(F)}
                  \rho_\lambda .
\end{equation}
The associated rational orbital trace formula is the
restriction-of-scalars form of Fox's theorem.
\end{proposition}
\begin{proof}
Let \(D_0=\Res_{F/\Q}D\). Then
\[
 D_0(\Q)=D(F),\qquad D_0(\A_\Q)=D(\A_F).
\]
The nondegenerate field trace identifies the \(F\)-linear
dual of \(\mathfrak d\) with the \(\Q\)-linear dual of its
restriction of scalars via
\[
 \lambda\longmapsto (X\longmapsto\tr_{F/\Q}\lambda(X)).
\]
This identification is rational-coadjoint equivariant.
Each nontrivial adelic character of \(F\backslash\A_F\) has
the form \(t\mapsto\psi_\Q(\tr_{F/\Q}(ct))\) with
\(c\in F^\times\). Thus the trace pairing with \(c\lambda\)
gives precisely \(\chi_\lambda\). A polarization remains a
polarization under restriction of scalars: isotropy is preserved,
and the radical of the traced alternating form is the restriction
of the radical of the original form, by nondegeneracy of trace.
The maximal-isotropic dimension therefore scales by \([F:\Q]\).
Exponential maps and induced representations agree under the
group identifications. Fox's Theorems 1.1 and 1.2 \cite{Fox}
applied to \(D_0\) give the result, transporting normalized
adelic measures.
\end{proof}
In particular for an \(F\)-vector space \(X\) the characters of
\(X(F)\backslash X(\A)\) are precisely \(x\mapsto\psi(\ell(x))\),
\(\ell\in X^*(F)\). We use Fourier uniqueness for continuous
functions on these compact groups; absolute convergence of their
Fourier series is not required.

\subsection{Explicit Heisenberg reconstruction}
Let \(X,Y\) be dual rational vector spaces with pairing \(b\).
The Heisenberg product is
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+b(x,y')).
\]
For \(f\) in the central \(\psi\)-isotypic space of \(L^2(\br H)\)
write \(f(x,y,z)=\psi(z)F_0(x,y)\). Rational invariance gives
\[
 F_0(x+\alpha,y+\beta)=\psi(-b(\alpha,y))F_0(x,y)
 \quad(\alpha\in X(F),\ \beta\in Y(F)).
\]
Expand \(F_0(x,y)=\sum_{\nu\in X(F)}c_\nu(x)\psi(b(\nu,y))\)
in the \(L^2\) sense. Then
\(c_\nu(x+\alpha)=c_{\nu+\alpha}(x)\), and hence
\begin{equation}\label{eq:theta}
 f(x,y,z)=\psi(z)\sum_{\nu\in X(F)}
                  c_0(x+\nu)\psi(b(\nu,y)).
\end{equation}
Parseval in \(y\) followed by unfolding in \(x\) yields
\(\|f\|_2^2=\int_{X(\A)}|c_0(x)|^2\,dx\) with normalized
quotient measures. The formula holds initially for Schwartz--Bruhat
data and extends by this norm identity. This is the Heisenberg
case of \eqref{eq:fox}; its vanishing version is all the
nonabelian Fourier theory needed below.

\begin{lemma}[Coefficient lifting]\label{lem:lift}
Let \(S\subset D\) be rational unipotent groups, \(f\) left
\(D(F)\)-invariant, and \(\chi\) as in \eqref{eq:coeff}.
If \(\cC_{S,\chi|_S}f\equiv0\), then
\(\cC_{D,\chi}f\equiv0\).
\end{lemma}
\begin{proof}
In a nilpotent Lie algebra every proper subalgebra has a
strictly larger normalizer. In fact, in the increasing central
series \(0=\mathfrak z_0\subset\cdots\subset\mathfrak z_t=\mathfrak d\)
take the first \(i\) with \(\mathfrak z_i\not\subset\mathfrak s\).
Then \([\mathfrak z_i,\mathfrak s]\subset\mathfrak z_{i-1}
\subset\mathfrak s\); adjoining one rational vector gives a
larger subalgebra in which \(\mathfrak s\) is an ideal.
Exponentiation and iteration produce a rational subgroup chain
from \(S\) to \(D\), each normal in the next.
For a normal step integrate first over the smaller compact
adelic quotient, then over the quotient group, using the
restriction of the character in each fiber. The hypothesis
kills the first integral at every translate and then each
successive integral. Thus no integration over nonnormal
subgroups is interchanged.
\end{proof}

\begin{lemma}[Root exchange]\label{lem:exchange}
Let \(C,X,Y\) be rational unipotent groups, with \(X,Y\) vector
groups normalizing \(C\), preserving a character \(\chi\) of
\(C(\A)\) trivial on \(C(F)\), and meeting \(C\) trivially.
Assume \(CX,CY\) are unipotent, \([X,Y]\subset C\), and
\(\chi([x,y])\) is the character of a nondegenerate rational
bilinear pairing of \(X,Y\). Extend \(\chi\) trivially on
\(X\) and on \(Y\), respectively. If \(f\) is invariant
on the left under \(C(F),X(F),Y(F)\), then
\begin{equation}\label{eq:exchange}
 \cC_{CX,\chi}f\equiv0\quad\Longleftrightarrow\quad
 \cC_{C,\chi}f\equiv0\quad\Longleftrightarrow\quad
 \cC_{CY,\chi}f\equiv0 .
\end{equation}
\end{lemma}
\begin{proof}
Put \(F_C=\cC_{C,\chi}f\). It is left invariant under
\(X(F),Y(F)\). Assuming the first vanishing, evaluate at
\(yg\), \(y\in Y(F)\), to obtain
\[
 0=\int_{\br X}F_C(xyg)\,dx
   =\int_{\br X}F_C(xg)\chi([x,y])\,dx.
\]
The second equality follows from rational \(Y\)-invariance and
\(C(\A)\)-equivariance, since conjugation by \(y\) preserves
\(\chi\). Nondegeneracy gives all Fourier characters of
\(\br X\). Thus \(F_C=0\). Interchange \(X,Y\) for the
other implication, and integrate for both converses. The
hypotheses ensure that these integrations are over the
indicated semidirect products.
\end{proof}

\section{Whittaker sums and the analytic input}\label{sec:chains}
Let \(G=\GL_n\), \(N=N_n\) its upper unitriangular group and
\(\psi_N(u)=\psi(\sum_{i=1}^{n-1}u_{i,i+1})\).
For a Whittaker vector \(\xi\) define
\begin{equation}\label{eq:UV}
 \begin{split}
 U_\xi(g)&=\sum_{\gamma\in N_{n-1}(F)\backslash\GL_{n-1}(F)}
    W_\xi\left(\begin{pmatrix}\gamma&0\\0&1\end{pmatrix}g\right),\\
 V_\xi(g)&=\sum_{\gamma\in N_{n-1}(F)\backslash\GL_{n-1}(F)}
    W_\xi\left(\begin{pmatrix}1&0\\0&\gamma\end{pmatrix}g\right).
 \end{split}
\end{equation}
The sums converge absolutely and locally uniformly
\cite[Lemma 6.1]{CPS94}. Rational mirabolic invariance
and the central character assumption make \(U_\xi\) invariant
under the stabilizer of \(H_0=\ker e_n^*\) in \(G(F)\),
and \(V_\xi\) under the stabilizer of \(\ell_0=Fe_1\).
Suppress \(\xi\) in the notation below.

For a rational hyperplane \(H\) and line \(\ell\) set
\begin{equation}\label{eq:flags}
 U_H(g)=U(ag)\ (aH=H_0),\qquad
 V_\ell(g)=V(bg)\ (b\ell=\ell_0),\quad a,b\in G(F).
\end{equation}
These are independent of the choices; for \(c\in G(F)\) they satisfy
\begin{equation}\label{eq:cov}
 U_H(cg)=U_{c^{-1}H}(g),\qquad V_\ell(cg)=V_{c^{-1}\ell}(g).
\end{equation}
We write \(U_\eta=U_{\ker\eta}\) and \(V_v=V_{Fv}\).

For a proper nonzero rational subspace \(T\subset F^n\), let
\(R_T=1+\Hom(F^n/T,T)\) be its stabilizer's unipotent radical.
The separate Whittaker sums have the cusp-type vanishing
\begin{equation}\label{eq:miracusp}
 \cC_{R_T,1}U_H=0\quad(T\subset H),\qquad
 \cC_{R_T,1}V_\ell=0\quad(\ell\subset T).
\end{equation}
Choose a rational basis of \(H\) adapted to \(T\) for the
first assertion; it is then the standard maximal-parabolic
vanishing of \cite[Lemma 6.1]{CPS94}. The second follows
by the transpose-inverse duality interchanging \(U,V\)
and the corresponding annihilator subspaces.

\begin{definition}\label{def:chain}
Choose independent rational vectors \(v_1,\ldots,v_L\) and a
rational complement \(M\). Let \(v_j^*\) be their coordinate
functionals vanishing on \(M\). The chain group
\(N(v_1,\ldots,v_L;M)\) is upper unitriangular on their span
and acts identically on \(M\). Write \(\cE_L\) for the identity
\begin{equation}\label{eq:chain}
 \cC_{N(v_1,\ldots,v_L;M),\chi}(U_{v_L^*}-V_{v_1})=0
\end{equation}
for every such chain, every generic character \(\chi\) with
nonzero rational simple-root coefficients, and every \(\xi\).
\end{definition}

\begin{proposition}[Cogdell--Piatetski-Shapiro input]\label{prop:input}
The analytic hypotheses through degree \(m\), \(1\le m\le n-2\),
imply \(\cE_L\) for every \(n-m\le L\le n-1\).
For a fixed \(m\), \(\cE_{n-m}\) is equivalent to the
projection identity \(E(n,m)\).
\end{proposition}
\begin{proof}
Theorem 2.2 of \cite{JL} gives \(E(n,m)\).
The case \(k=n-m\) of their Proposition 2.3, formula (2.1),
removes the rectangular variables. The resulting group is
the chain on the last \(n-m\) coordinates, with first
\(m\) coordinates complementary. The sums are
\(U_{e_n^*},V_{e_{m+1}}\): their permutation \(\alpha_m\)
fixes the last covector and sends \(e_{m+1}\) to \(e_1\).
Rational conjugation via \eqref{eq:cov} gives all chains.
Rescaling successive basis vectors gives all generic rational
characters without changing the flags. Conversely this standard
chain is their condition (2.1) with \(k=n-m\), equivalent to
\(E(n,m)\). Apply the argument at every smaller degree.
\end{proof}
The original projection identity also says that the coefficient
on the block unipotent radical of type \((m+1,1^{n-m-1})\)
with character supported on the last \(n-m\) chain agrees
for these two sums (case \(k=1\) of \cite[Proposition 2.3]{JL}).
By \cite[Theorem 2.4]{JL}, for \(n>3\), \(\cE_3\) is
equivalent to
\begin{equation}\label{eq:center}
 \int_{F\backslash\A}(U-V)((1+z E_{1n})g)\,dz=0.
\end{equation}
We use these established assertions only in their stated ranges.

\section{Two-sided separability for block radicals}\label{sec:sep}
\begin{proposition}\label{prop:sep}
Let \(h\ge3\) and assume \(\cE_{h+1},\cE_{h+2}\).
Consider a rational decomposition
\[
 F^n=A\oplus Fw_2\oplus\cdots\oplus Fw_{h-1}\oplus B,
 \qquad \dim A,\dim B\ge2.
\]
Let \(D\) be its block upper unipotent radical. Choose
\(v\in A,\alpha\in A^*,w\in B,\eta\in B^*\) with
\(\alpha(v)=\eta(w)=1\). Extend covectors by zero on other
summands. For the character
\begin{equation}\label{eq:Dchar}
 \chi_D(u)=\psi\left(\alpha(u_{A,w_2})+
 \sum_{j=2}^{h-2}u_{w_j,w_{j+1}}+u_{w_{h-1},B}(w)\right)
\end{equation}
one has \(\cC_{D,\chi_D}(U_\eta-V_v)=0\).
\end{proposition}
\begin{proof}
Set \(A_0=\ker\alpha\subset A,B_0=\ker\eta\subset B\).
The commuting vector groups
\[
 L=\{1+x\alpha:x\in A_0\},\qquad
 R=\{1+w\zeta:\zeta\in B^*,\ \zeta(w)=0\}
\]
normalize \(D\) and preserve \(\chi_D\): \(\alpha\)
is fixed by \(L\) and \(w\) by \(R\).
For rational nonzero directions \(x\in A_0\), \(\zeta\in B^*\)
with \(\zeta(w)=0\), let
\(l_x(t)=1+tx\alpha\), \(r_\zeta(s)=1+sw\zeta\), with
one-dimensional groups \(L_x,R_\zeta\). Choose \(y\in B_0(F)\)
with \(\zeta(y)=1\). Put
\[
 P=\cC_{D,\chi_D}U_\eta,\quad Q=\cC_{D,\chi_D}V_v,\quad
 P_\zeta=\cC_{D,\chi_D}U_\zeta,\quad Q_x=\cC_{D,\chi_D}V_x.
\]

\emph{Step 1: three comparisons.}
The chain \((x,v,w_2,\ldots,w_{h-1},w)\) of length \(h+1\)
lies in \(D L_x\). Choose coordinate covectors of \(v,w\)
equal to \(\alpha,\eta\). The first line is \(Fx\),
the last hyperplane \(\ker\eta\).
Extend \(\chi_D\) to \(D L_x\) by \(\psi(\lambda t)\) on
\(L_x\); for \(\lambda\ne0\) its restriction is generic.
Both sums are invariant under \((D L_x)(F)\).
By \(\cE_{h+1}\) and Lemma~\ref{lem:lift}, all nonzero
\(L_x\)-Fourier coefficients of \(P-Q_x\) vanish. Hence
\begin{equation}\label{eq:leftsep}
                  P-Q_x\text{ is left }L_x(\A)\text{-invariant}.
\end{equation}
The chain \((v,w_2,\ldots,w_{h-1},w,y)\), with coordinate
covectors of \(w,y\) equal to \(\eta,\zeta\), similarly gives
\begin{equation}\label{eq:rightsep}
                  P_\zeta-Q\text{ is left }R_\zeta(\A)\text{-invariant}.
\end{equation}
Finally use \((x,v,w_2,\ldots,w_{h-1},w,y)\) of length \(h+2\)
in \(D L_x R_\zeta\), with the same coordinate choices.
Its endpoint flags are \(Fx,\ker\zeta\), fixed by the group.
The extended character with nonzero coefficients on both
added directions is generic on the chain.
By \(\cE_{h+2}\) and Lemma~\ref{lem:lift}, the function
\((t,s)\mapsto(P_\zeta-Q_x)(l_x(t)r_\zeta(s)g)\)
on \((F\backslash\A)^2\) has no Fourier coefficients
with both indices nonzero. It is therefore additively
separable, i.e. the value at \((t,s)\) is the sum of values
at \((t,0),(0,s)\) minus that at \((0,0)\).
All complements used here exist: the selected coordinate
covectors give the dual basis on the chain, and their
common kernel is the required complement.

Since
\(P-Q=(P-Q_x)+(P_\zeta-Q)-(P_\zeta-Q_x)\), the difference
\(\Delta=P-Q\) satisfies
\begin{equation}\label{eq:mixed}
 \Delta(lrg)-\Delta(lg)-\Delta(rg)+\Delta(g)=0
\end{equation}
for each \(l\in L_x(\A), r\in R_\zeta(\A)\) and every
rational choice of directions.

\emph{Step 2: separate zero averages.}
The full radical \(R_{A_0}=1+\Hom(F^n/A_0,A_0)\)
lies in \(D L\): the component from \(Fv\) is in \(L\)
and all later components are in \(D\). The extended character
is trivial on it. Its target is contained in both
\(\ker\eta\) and \(\ker\zeta\). Apply \eqref{eq:miracusp}
and Lemma~\ref{lem:lift} to the extended group. This gives
\begin{equation}\label{eq:LP}
                        \avg L P=\avg L P_\zeta=0.
\end{equation}
Here \(\avg L\) means integration over the full \(\br L\)
of left translates of the indicated left \(L(F)\)-invariant
function. Similarly take \(T=A\oplus\bigoplus_{j=2}^{h-1}Fw_j
\oplus Fw\). The radical \(R_T=1+\Hom(B_0,T)\) lies in
\(D R\), with component into \(Fw\) in \(R\).
The extended character is trivial on it (the last adjacent
block is evaluated at \(w\)). Both flag lines lie in
\(T\). Hence
\begin{equation}\label{eq:RQ}
                        \avg R Q=\avg R Q_x=0.
\end{equation}
These are full vector-group averages, not merely averages
along individual rational directions.

\emph{Step 3: missing rational invariances.}
For \(l\in L_x(F)\), \(P\) is left \(l\)-invariant.
Thus \eqref{eq:mixed} gives left \(R_\zeta(\A)\)-invariance
of \(g\mapsto Q(lg)-Q(g)\) for every rational \(\zeta\).
The directions span \(R(\A)\). Its full \(R\)-average
vanishes by \eqref{eq:RQ} and commutativity, so this difference
is zero. Varying \(x\) gives left \(L(F)\)-invariance of \(Q\).
Interchange the roles, using rational \(R\)-invariance of
\(Q\) and \eqref{eq:LP}, to prove left \(R(F)\)-invariance
of \(P\). Both are now periodic in both variables.

\emph{Step 4: cross averages and conclusion.}
Take the full \(L\)-average of \eqref{eq:rightsep}.
By \eqref{eq:LP}, \(\avg L Q\) is invariant under each
\(R_\zeta(\A)\) and hence under \(R(\A)\); its \(R\)-average
is zero by \eqref{eq:RQ}. Thus \(\avg L Q=0\).
The full \(R\)-average of \eqref{eq:leftsep} likewise gives
\(\avg R P=0\). The difference \(\Delta\) has both zero averages.
The identity \eqref{eq:mixed} extends to all \(l\in L(\A)\),
\(r\in R(\A)\), by writing each in rational basis directions
with adelic coefficients and telescoping the identity at
successive base points. Integrate over \(\br L\times\br R\).
The first three terms have zero integral and the last term is
\(\Delta(g)\). Thus \(\Delta=0\).
\end{proof}

\section{Descent: complementary cuspidality}\label{sec:descent1}
In this and the next section assume
\begin{equation}\label{eq:range}
 n=h+d,\qquad h\ge3,\quad d\ge h+1,\qquad
 \cE_L\text{ for }h+1\le L\le n-1.
\end{equation}
We prove \(\cE_h\). Fix a rational decomposition
\(F^n=C\oplus W\), \(\dim C=d\), with basis
\(w_1,\ldots,w_h\) of \(W\). Let \(Y\) be the radical of
type \((d+1,1^{h-1})\) for blocks
\[
 C\oplus Fw_1,\quad Fw_2,\ldots,Fw_h.
\]
Its character \(\chi_Y\) is generic on the \(W\)-chain and
trivial on maps \(Fw_j\to C\), \(j\ge2\). Put
\begin{equation}\label{eq:Phi}
 U_w=U_{w_h^*},\quad V_w=V_{w_1},\qquad
 \Phi=\cC_{Y,\chi_Y}(U_w-V_w).
\end{equation}
We seek \(\Phi=0\), which gives the projection identity
for degree \(d=n-h\) by Section~\ref{sec:chains}.
The embedded \(\GL(C)(F)\) normalizes \(Y,\chi_Y\) and
preserves both flags, so for each \(g\), the function
\(c\mapsto\Phi(cg)\) is left \(\GL(C)(F)\)-invariant.

\begin{proposition}\label{prop:cusp}
For each \(g\), all proper maximal-parabolic constant terms
of \(c\mapsto\Phi(cg)\) on \(\GL(C)\) vanish.
\end{proposition}
\begin{proof}
Fix a rational split \(C=A_0\oplus B_0\) with both summands
nonzero. Its radical \(Z=1+\Hom(B_0,A_0)\) normalizes
\(Y,\chi_Y\); the constant term equals
\begin{equation}\label{eq:cuspterm}
              \cC_{YZ,\chi_Y}(U_w-V_w)(g),
\end{equation}
extending the character trivially to \(Z\).
For \(2\le j\le h\) let
\[
 X_j=1+\Hom(Fw_j,B_0),\qquad
 T_{j-1}=1+\Hom(B_0,Fw_{j-1}).
\]
For \(x:w_j\mapsto b\), \(t:B_0\to Fw_{j-1}\) given by
\(\beta\in B_0^*\), the commutator character is
\begin{equation}\label{eq:perfect}
                      \chi_Y([1+x,1+t])=\psi(-\beta(b)).
\end{equation}
Exchange \(X_j\) for \(T_{j-1}\) in increasing order
\(j=2,\ldots,h\). The common group before adjoining either
root group has generators
\begin{equation}\label{eq:common1}
 \begin{gathered}
 N_W,\quad Z,\quad 1+\Hom(Fw_r,A_0)\ (2\le r\le h),\\
 X_r\ (r>j),\qquad T_u\ (1\le u<j-1).
 \end{gathered}
\end{equation}
Its character is generic on \(N_W\), trivial on other roots.
The group and character checks are as follows. Commuting
\(Z\) with \(X_r\) gives maps \(Fw_r\to A_0\);
commuting maps \(Fw_r\to A_0\) with \(T_u\) gives maps
\(B_0\to A_0\). Commutators with \(N_W\) increase the
source index of an \(X\)-map or decrease the target index
of a \(T\)-map. The opposite cross commutators
\([X_r,T_u]\) give maps \(Fw_r\to Fw_u\) with
\(r-u\ge2\), so are trivial under the character.
These statements also hold after adjoining either exchanged
group individually; the commutator of the two exchanged
groups is the single adjacent-root pairing \eqref{eq:perfect}.
The groups are upper triangular in an order starting with
\(A_0\), then the early \(w\)'s, then \(B_0\), then the
later \(w\)'s. Thus both extensions are unipotent, normalize
the common group and preserve its character.
All rational groups used fix \(w_1,w_h^*\); the required
rational invariance holds for \(U_w-V_w\).

By Lemma~\ref{lem:exchange}, vanishing is equivalent after
each exchange. The final group is precisely the block radical
for
\[
 A_0\oplus Fw_1,\quad Fw_2,\ldots,Fw_{h-1},\quad
 Fw_h\oplus B_0 .
\]
The character is \eqref{eq:Dchar} with
\(v=w_1,w=w_h,\alpha=w_1^*,\eta=w_h^*\).
The endpoint blocks have dimension at least two.
Proposition~\ref{prop:sep}, applicable by \eqref{eq:range},
kills this coefficient. Hence \eqref{eq:cuspterm} vanishes
for every rational split.
\end{proof}

\begin{lemma}[Cuspidal Fourier detection]\label{lem:detect}
Let \(f\) be continuous and left \(\GL_d(F)\)-invariant on
\(\GL_d(\A)\), with zero maximal-parabolic constant terms
at every translate. If its standard generic \(N_d\)-coefficient
vanishes identically, then \(f=0\).
\end{lemma}
\begin{proof}
For \(1\le j\le d\), let \(D_j\) be the radical of type
\((j,1^{d-j})\), and
\[
 f_j=\cC_{D_j,\chi_j}f,\qquad
 \chi_j(u)=\psi\left(\sum_{i=j}^{d-1}u_{i,i+1}\right).
\]
Thus \(f_1\) is generic and \(f_d=f\).
For \(j\ge2\), expand \(f_j\) on the last-column vector
group \(X_j\) of the embedded \(\GL_j\).
It normalizes \(D_j,\chi_j\); the coefficient with character
\(\psi(x_{j-1,j})\) is \(f_{j-1}\).
The rational \(\GL_{j-1}(F)\) fixes \(\chi_j\) and acts
transitively on the nonzero Fourier characters of \(X_j\).
Thus \(f_{j-1}=0\) kills all nonzero Fourier coefficients of
\(f_j\). Its zero coefficient is the coefficient on \(D_{j-1}\)
with character \(\chi_j\) (trivial on \(X_j\)).
The character is trivial on the radical of type
\((j-1,d-j+1)\) inside \(D_{j-1}\), whose constant term
vanishes. Lemma~\ref{lem:lift} kills this last coefficient.
Fourier uniqueness gives \(f_j=0\). Induction proves the lemma.
\end{proof}
It remains to kill the generic coefficient on the complementary
group. No analytic growth or spectral hypothesis on \(\Phi\)
has been needed.

\section{Descent: mixed chains and staircase exchange}\label{sec:descent2}
Fix a rational basis \(a_1,\ldots,a_d\) of \(C\).
Use dual coordinate covectors of the combined basis.
Write \(N_a,N_w\) for the two upper unitriangular chain
groups, \(U_a=U_{a_d^*},V_a=V_{a_1}\). For distinct basis
vectors \(b,c\), \(E_{b,c}=bc^*\) denotes a root matrix;
a root list denotes the additive subgroups \(1+tE_{b,c}\).

Let \(K_0=Y N_a\). Its generators are \(N_a,N_w\) and
\begin{equation}\label{eq:K0roots}
                 E_{a_i,w_j}\quad(1\le i\le d,\ 2\le j\le h).
\end{equation}
Its character \(\chi_0\) is generic on both chains and
trivial on cross roots, explicitly
\[
 \chi_0(u)=\psi\left(\sum_{i=1}^{d-1}u_{a_i,a_{i+1}}+
                       \sum_{j=1}^{h-1}u_{w_j,w_{j+1}}\right).
\]
The generic complementary coefficient of \(\Phi\) is therefore
\(\cC_{K_0,\chi_0}(U_w-V_w)\).

\begin{lemma}[First mixed chain]\label{lem:firstmixed}
Under \eqref{eq:range},
\(\cC_{K_0,\chi_0}(U_w-V_a)=0\).
\end{lemma}
\begin{proof}
Use the chain of length \(d+1\)
\begin{equation}\label{eq:mixed1}
                     (a_1,\ldots,a_{d-1},a_d+w_{h-1},w_h).
\end{equation}
Choose covectors \(a_1^*,\ldots,a_d^*,w_h^*\) and
their common kernel as complement. All upper roots
lie in \(K_0\): between the first \(d\) nodes they
are the ordinary \(a\)-roots, and the roots from the
last node into the first \(d-1\) nodes are \(E_{a_i,w_h}\).
The final adjacent root is
\(E_{a_d,w_h}+E_{w_{h-1},w_h}\).
The restricted character is generic with coefficient one
on adjacent roots and zero on nonsimple roots.
Its flags are \(Fa_1,\ker w_h^*\); both sums are
\(K_0(F)\)-invariant for these flags.
Since \(h+1\le d+1\le n-1\), apply \(\cE_{d+1}\)
and then Lemma~\ref{lem:lift}.
\end{proof}

\begin{lemma}[Staircase exchange]\label{lem:stairs}
Let \(K_1\) have internal generators \(N_a,N_w\) and cross roots
\begin{equation}\label{eq:K1roots}
 \begin{array}{ll}
 E_{a_i,w_j}:&2\le j\le h,\quad 1\le i<j,\\
 E_{w_u,a_k}:&1\le u\le h-1,\quad u+1\le k\le d .
 \end{array}
\end{equation}
Let \(\chi_1\) be generic on the original chains and trivial
on cross roots. For \(f=V_a-V_w\),
\begin{equation}\label{eq:stairs}
 \cC_{K_0,\chi_0}f\equiv0
       \quad\Longleftrightarrow\quad\cC_{K_1,\chi_1}f\equiv0.
\end{equation}
\end{lemma}
\begin{proof}
In increasing column order \(j=2,\ldots,h\), and for each
column decreasing row order \(i=d,d-1,\ldots,j\), replace
\(E_{a_i,w_j}\) by \(E_{w_{j-1},a_i}\). Their pairing is
\begin{equation}\label{eq:step}
 \chi([1+tE_{a_i,w_j},1+sE_{w_{j-1},a_i}])=\psi(-ts).
\end{equation}
At step \((i,j)\), after removing \(E_{a_i,w_j}\), the common
group has the two internal chains and exactly this pattern:
\begin{equation}\label{eq:pattern}
\begin{array}{c|c|c}
 \text{root}&\text{column/target index}&\text{other index}\\ \hline
 E_{a_l,w_r}&2\le r<j&1\le l\le r-1\\
 E_{a_l,w_j}&r=j&1\le l\le i-1\\
 E_{a_l,w_r}&j<r\le h&1\le l\le d\\ \hline
 E_{w_u,a_k}&1\le u<j-1&u+1\le k\le d\\
 E_{w_{j-1},a_k}&u=j-1&i+1\le k\le d .
\end{array}
\end{equation}
Empty ranges contribute nothing. The character is generic on
the two chains and trivial on these cross roots.

To check closure and the character, use
\([E_{p,q},E_{r,s}]=\delta_{q,r}E_{p,s}-\delta_{s,p}E_{r,q}\).
Brackets with internal roots decrease a cross-root target
index or increase its source index, staying in the table.
Cross roots of the same kind commute. For opposite kinds
the bracket is an internal \(a\)-root if \(r=u\), or an
internal \(w\)-root if \(k=l\). In the first case
\(l\le r-1\), \(k\ge r+1\), so \(k-l\ge2\).
In the second case \(r-u\ge2\): for \(r<j\) use
\(l\le r-1\), \(k\ge u+1\); for \(r=j\) one must have
\(u<j-1\); for \(r>j\) use \(u\le j-1\).
Every resulting internal root is nonsimple.

Adjoining the removed root \(E_{a_i,w_j}\) obeys the same
checks: the potentially adjacent opposite root with
\(u=j-1\) has \(k\ge i+1\), not \(k=i\).
Adjoining instead \(E_{w_{j-1},a_i}\), the case \(r=j\)
cannot have \(l=i\); for \(r>j\) the \(w\)-gap is at least
two; and for \(r=j-1\) the \(a\)-gap is at least two
since \(l\le j-2\), \(i\ge j\).
Brackets with internal roots remain in the common group.
Thus each added root normalizes the common group and
preserves the character. The only simple-root pairing between
the two added roots is \eqref{eq:step}.

Both extensions are unipotent: explicitly order the basis
with prefix \(a_1,w_1,\ldots,a_{j-2},w_{j-2}\) followed by
the following tails, respectively:
\[
\begin{array}{ll}
 CX:& a_{j-1},\ldots,a_i,\ w_{j-1},\ 
 a_{i+1},\ldots,a_d,\ w_j,\ldots,w_h;\\
 CY:& a_{j-1},\ldots,a_{i-1},\ w_{j-1},\
 a_i,\ldots,a_d,\ w_j,\ldots,w_h .
\end{array}
\]
Empty strings are omitted. In each case all included roots
go from a later source to an earlier target.
The bracket closure verified above equivalently gives
closure under the elementary root-group commutators;
the prescribed character extends trivially on the added root.

Crucially every rational root group used fixes both
\(a_1,w_1\). Sources of original cross roots are \(w_j\),
\(j\ge2\); sources of new roots are \(a_i\), \(i\ge j\ge2\);
the internal chains also fix both first vectors. Thus
\(V_a-V_w\) has the needed invariances. Apply
Lemma~\ref{lem:exchange} at every step. The unexchanged
roots have \(i<j\), and the added ones have
\(1\le u\le h-1,k\ge u+1\), giving \eqref{eq:K1roots}
and \eqref{eq:stairs}.
\end{proof}

\begin{lemma}[Second mixed chain]\label{lem:secondmixed}
Under \eqref{eq:range},
\(\cC_{K_1,\chi_1}(V_a-V_w)=0\).
\end{lemma}
\begin{proof}
The group \(K_1\) fixes \(a_d^*\), since its cross roots
with target in \(C\) have target index \(i<j\le h\le d-1\).
It also fixes both first vectors.
The chain \((a_1,\ldots,a_d)\) lies in \(K_1\)
with flags \(Fa_1,\ker a_d^*\). Apply \(\cE_d\) and lift:
\begin{equation}\label{eq:UaVa}
                       \cC_{K_1,\chi_1}(U_a-V_a)=0 .
\end{equation}
Next use the length-\(d\) mixed chain
\begin{equation}\label{eq:mixed2}
                         (w_1,w_2+a_2,a_3,\ldots,a_d)
\end{equation}
with covectors \(w_1^*,w_2^*,a_3^*,\ldots,a_d^*\).
The first two adjacent roots are \(E_{w_1,w_2}\) and
\(E_{w_2,a_3}+E_{a_2,a_3}\).
The other roots are internal \(a\)-roots, \(E_{w_1,a_k}\),
or sums \(E_{w_2,a_k}+E_{a_2,a_k}\) for \(k\ge3\).
All belong to \(K_1\) by \(h\ge3\).
The restriction of the character is generic: it detects the
\(w_1,w_2\) entry, the \(a_2,a_3\) entry and remaining
adjacent \(a\)-entries. The flags are \(Fw_1,\ker a_d^*\).
Another application of \(\cE_d\) and lifting gives
\begin{equation}\label{eq:UaVw}
                       \cC_{K_1,\chi_1}(U_a-V_w)=0 .
\end{equation}
Subtract \eqref{eq:UaVa} from \eqref{eq:UaVw}.
\end{proof}

\begin{proposition}[Half-rank descent]\label{prop:descent}
For \(3\le h\) and \(n-h\ge h+1\), if \(\cE_L\)
holds for every \(h+1\le L\le n-1\), then \(\cE_h\) holds.
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:secondmixed} and \ref{lem:stairs} give
\(\cC_{K_0,\chi_0}(V_a-V_w)=0\).
Lemma~\ref{lem:firstmixed} gives
\(\cC_{K_0,\chi_0}(U_w-V_a)=0\).
Add the identities:
\begin{equation}\label{eq:genericzero}
                       \cC_{K_0,\chi_0}(U_w-V_w)=0.
\end{equation}
This is the generic coefficient of \(c\mapsto\Phi(cg)\)
on \(\GL(C)\) at every translate. Proposition~\ref{prop:cusp}
has killed its constant terms. Lemma~\ref{lem:detect} implies
\(\Phi=0\). This is the projection identity for degree \(d\),
equivalent to \(\cE_h\) by Proposition~\ref{prop:input}.
\end{proof}

\begin{remark}
If the known maximal twist degree is \(m\) and the next
projection has degree \(m+1\), set \(h=n-m-1\), \(d=m+1\).
The condition \(d\ge h+1\) is equivalent to
\(2m+1\ge n\), i.e. \(m\ge\lfloor n/2\rfloor\).
In particular the long chains \(\cE_d,\cE_{d+1}\)
and the separability inputs \(\cE_{h+1},\cE_{h+2}\)
are among the available projections.
\end{remark}

\section{The central average and rectangular Fourier inversion}
\label{sec:end}
\begin{proposition}[Rectangular four-period identity]\label{prop:rectangle}
Assume \(n\ge5\). If \eqref{eq:center} holds at every translate,
then \(U_\xi=V_\xi\) for every \(\xi\).
\end{proposition}
\begin{proof}
Fix \(\xi\) and take the standard split \(F^n=A\oplus B\)
with \(A=\langle e_1,\ldots,e_{n-2}\rangle\),
\(B=\langle e_{n-1},e_n\rangle\).
The abelian radical \(N_{A,B}=1+\Hom(B,A)\) fixes both
endpoint flags. For \(\Lambda\in\Hom(A,B)(F)\), define
\begin{equation}\label{eq:rect}
 \cR_\Lambda f(g)=\int_{\br{N_{A,B}}}
                   f((1+X)g)\psi(-\tr(\Lambda X))\,dX .
\end{equation}
It suffices to prove \(\cR_\Lambda(U-V)=0\) for every \(\Lambda\).

Because \(\dim A=n-2>2=\dim B\), choose a nonzero rational
\(v\in\ker\Lambda\). Choose \(0\ne\ell\in B^*(F)\)
annihilating \(\Lambda(e_1)\). Write \(\eta=e_n^*|_B\).
Take \(a\in\GL(A)(F),b\in\GL(B)(F)\) with
\(a^{-1}e_1=v,\eta b=\ell\), embedded trivially on the
other blocks. They commute; \(U(a g)=U(g),V(b g)=V(g)\).
Define \(U_b(g)=U(bg)\), \(V_a(g)=V(ag)\); both are
left rationally invariant under the rectangular group,
because \(a,b\) normalize it.

Apply \eqref{eq:center} at \(ag,abg,bg\).
Conjugating the central root group gives the following
three zero-average identities:
\begin{equation}\label{eq:four}
 \begin{array}{c|c|c}
     \text{translate}&\text{root direction}&\text{difference}\\ \hline
     a&v\eta&U-V_a\\
     ab&v\ell&U_b-V_a\\
     b&e_1\ell&U_b-V .
 \end{array}
\end{equation}
Indeed the root at \(cg\) becomes \(c^{-1}E_{1n}c\)
when the function is translated as \((U-V)(c\,\cdot)\).
The three directions are in the rectangular group and are
annihilated by its \(\Lambda\)-character, since
\[
 \tr(\Lambda v\eta)=0,\quad\tr(\Lambda v\ell)=0,quad
                 \tr(\Lambda e_1\ell)=\ell(\Lambda e_1)=0.
\]
Coefficient lifting (or ordinary abelian Fubini) gives
\[
          \cR_\Lambda U=\cR_\Lambda V_a
                         =\cR_\Lambda U_b=\cR_\Lambda V.
\]
Since every rectangular Fourier character is indexed by
\(\Lambda\), Fourier uniqueness proves \(U=V\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(n=2,3,4\) use the classical converse theorems
\cite{JL70,JPSS79,CPS96,CPS99}; the required degrees
are respectively \(1,1,2\).
Let \(n\ge5\), \(r=\lfloor n/2\rfloor\).
Proposition~\ref{prop:input} gives \(\cE_L\) for
\(n-r\le L\le n-1\). If \(n-r=3\), as for \(n=5,6\),
we already have \(\cE_3\). Otherwise start with
\(h=n-r-1\) and apply Proposition~\ref{prop:descent},
successively decreasing \(h\) through \(3\).
At the first step \(d=r+1\ge h+1\), and this persists
as \(h\) decreases. We obtain \(\cE_3\).
Jacquet--Liu's Theorem 2.4 gives \eqref{eq:center};
Proposition~\ref{prop:rectangle} gives \(U_\xi=V_\xi\)
for every \(\xi\).

The common function is invariant under the rational endpoint
parabolics, which generate \(G(F)\); it is therefore
automorphic on the left. All maximal-parabolic constant terms
vanish by \eqref{eq:miracusp} and rational conjugation.
The standard Whittaker-sum estimates of \cite{CPS94}
give smoothness and the requisite growth properties.
Unfolding its generic Whittaker coefficient recovers
\(W_\xi\) \cite[Lemma 6.3]{CPS94}. Consequently
\(\xi\mapsto U_\xi\) is an injective right-translation
intertwiner. The usual Whittaker-sum automorphy criterion
\cite{CPS94,JL} embeds \(\pi\) into the cuspidal automorphic
spectrum, completing the proposed proof.
\end{proof}

\section{Low-rank checks and scope}
For \(\GL_5\), twists of degrees one and two give
\(\cE_4,\cE_3\). The central average follows from
Jacquet--Liu, and the rectangular character matrix in
\eqref{eq:rect} has size \(2\times3\), hence has a
nontrivial kernel. The three comparisons \eqref{eq:four}
are the explicit identity completing this case.
For \(\GL_6\) the argument is identical with a \(2\times4\)
matrix.

For \(\GL_7\) the first genuinely new descent step is
\(h=3,d=4\), starting with twists through degree three.
The staircase consists of
\[
\begin{array}{ll}
 E_{a_4,w_2}\leftrightarrow E_{w_1,a_4},&
 E_{a_3,w_2}\leftrightarrow E_{w_1,a_3},\\
 E_{a_2,w_2}\leftrightarrow E_{w_1,a_2},&
 E_{a_4,w_3}\leftrightarrow E_{w_2,a_4},\\
 E_{a_3,w_3}\leftrightarrow E_{w_2,a_3}.&
\end{array}
\]
The mixed chains are \((a_1,a_2,a_3,a_4+w_2,w_3)\)
and \((w_1,w_2+a_2,a_3,a_4)\), of lengths five and four:
both conditions are supplied by the original twist hypothesis.
The exchange table \eqref{eq:pattern} handles all subsequent
ranks without a case distinction.

The argument concerns the unrestricted family of cuspidal
twists in the specified range. It does not address prescribed
ramification, the local converse theorem, or a smaller bound.
The full Fox decomposition is explanatory context; only its
elementary Fourier and Heisenberg mechanism is used in the
descent. The argument is independent of any recent claimed
half-rank proof in the precise sense that none is invoked.
Independent specialist verification of the new descent,
in particular the two-sided separability and the exchange
table, is recommended before submission or citation as
an established theorem.

\end{document}